\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Pseudoline incidences above n\textasciicircum{}2/3},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 52C30, 52C35, 52C10},
  pdfkeywords={pseudoline arrangement, incidences, wiring diagram, weak Dirac problem, zonotopal tiling}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\title[Pseudoline incidences above $n^{2}/3$]{Pseudoline incidences above $n^{2}/3$}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $1$ of $1$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/pseudoline-incidences-above-n2-3}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Let $I$ count incidences between $n$ pseudolines in an arrangement in the real projective plane and their vertices, and let $r_v$ be the number of pseudolines through a vertex $v$. For every $0<\varepsilon<1$ and all sufficiently large $n$ depending on $\varepsilon$, we prove $I\ge(89828723/268125000)(n^2-\sum_{r_v\ge\varepsilon n} r_v^2)-\varepsilon n^2$, including for pencils. For all sufficiently large $n$, if every $r_v\le n/200$, then $I>(1/3+1/100000)n^2$ and some pseudoline has at least $\lceil n/3\rceil+1$ vertices. An earlier theorem gave a surplus under a fractional cap with an unspecified constant. We obtain explicit constants by removing large crossing polygons from a tiling and bounding the remaining pairs by a trigonometric polynomial. The proof gives no numerical size thresholds. Lean verifies the main theorem, which gives both estimates, and a supporting counting lemma without external hypotheses. Companion page and archive: \url{https://mathdiscoveries.org/results/pseudoline-incidences-above-n2-3}.
\end{abstract}

\maketitle

\section{What a large crossing costs}\label{sec:question}
Take $n-1$ lines through a point and a last line missing it, with $n\ge4$. The first point contributes $n-1$ incidences and the new crossings contribute $2(n-1)$. Yet in general position the same number of lines gives $n(n-1)$ incidences. We seek a lower bound that charges the loss in incidences to the largest crossings.

Work in the real projective plane. A pseudoline is a simple closed curve with connected complement. An arrangement consists of $n\ge1$ distinct pseudolines, every two meeting at exactly one point and crossing there. Crossing means that in local coordinates the two traces are the coordinate axes. The curves need not be straightenable. A pencil is an arrangement in which all curves pass through one point. The vertices are precisely the points on at least two curves. Write $r_v$ for the number through $v$, $d_i$ for the number of distinct vertices on curve $i$, and $I=\sum_v r_v$. Put
\[
 c=\frac{89828723}{268125000},\qquad
 B_\varepsilon=\sum_{r_v\ge\varepsilon n} r_v^2 .
\]

\begin{theorem}\label{thm:cut}
For every real $0<\varepsilon<1$ there is an integer $N(\varepsilon)$ such that every arrangement with $n\ge N(\varepsilon)$ satisfies
\begin{equation}\label{eq:cut}
 I\ge c(n^2-B_\varepsilon)-\varepsilon n^2 .
\end{equation}
There is an absolute integer $N_0$ such that for $n\ge N_0$, if every $r_v\le n/200$, then
\begin{equation}\label{eq:cap}
 I>(1/3+1/100000)n^2,\quad
 \max_i d_i\ge\lceil n/3\rceil+1 .
\end{equation}
For the same $n$, if every $d_i\le\lceil n/3\rceil$, some $r_v>n/200$.
\end{theorem}

A pencil of $n\ge2$ curves has $B_\varepsilon=n^2$. In the opening example $B_\varepsilon=(n-1)^2$ for fixed $\varepsilon$ and large $n$. In both cases \eqref{eq:cut} eventually gives a negative lower bound. It improves on $n^2/3$ precisely when $cB_\varepsilon/n^2+\varepsilon<c-1/3$. With only double crossings the cap holds from $n=400$ on. Since every arrangement with $n\ge2$ has a crossing, the cap is impossible for $2\le n<400$. Thus $400$ marks the first possible size for the cap among arrangements with at least two curves. Theorem~\ref{thm:cut} proves that finite thresholds $N(\varepsilon)$ and $N_0$ exist but gives no numerical value for either.

\subsection{Earlier bounds}
Hughes \cite{surplus} proved the following bound.

\begin{theorem}[Earlier surplus]\label{thm:earlier}
For some absolute $\delta\in(0,1)$, every nonpencil with $n\ge3$ and all $r_v\le\delta n$ has $I>(1/3+\delta)n^2$.
\end{theorem}

Since two pseudolines meet, the cap in Theorem~\ref{thm:earlier} forces $\delta n\ge2$. Thus $I/n>n/3+\delta n\ge n/3+2$, so some pseudoline has at least $\lceil n/3\rceil+1$ vertices. The theorem leaves $\delta$ unspecified. In \eqref{eq:cap} the cap and the surplus have different explicit constants. For the cap $n/200$ the proof gives a limiting lower bound of $199c/200$ for $I/n^2$, leaving room for the stated surplus when $n$ is sufficiently large. We extend the tiling and Fourier argument of that paper by separating the polygons of the largest crossings and choosing a degree-six cosine polynomial. We make no optimality claim for $c$.

For $n\ge3$ distinct straight lines in the complex projective plane, Langer \cite{langer} gives $I\ge n^2/3+n$ if no point lies on more than $2n/3$ lines. See de Zeeuw \cite{dezeeuw} for the dual form and Payne and Wood \cite{payne} for an earlier real incidence estimate. Thus in this range Langer already implies \eqref{eq:cut} whenever its right side is at most $n^2/3+n$, and implies the degree conclusion under our cap. By duality Han \cite{han} gives the degree conclusion for every nonpencil of real lines. For $n\ge3$ distinct nonconcurrent complex projective lines, Theorem~1.3 of Kroeker and Lund \cite{kroeker} likewise gives a line with at least $n/3+1$ vertices by duality. Kroeker and Lund \cite[Corollary~3.4]{kroeker} also recover $I\ge n^2/3+n$ when no point lies on more than $2n/3$ lines. In the dual plane the two conditions are $1\le n/3$ and at most $2n/3$ collinear points. Choosing the line at infinity away from the finite dual point set preserves collinearity and the spanned lines. Kroeker and Lund credit two papers of de Borbon and Panov for the incidence inequality. In the plane, the frame argument of de Borbon and Panov \cite[Corollary~4.1]{frames} assumes strict nonconcentration, namely $n>3$ and fewer than $2n/3$ lines through each point. They choose a balanced Hermitian metric so that the unit normals form a tight frame. Like Kroeker and Lund, they sum squared absolute inner products of unit vectors, the squared cosines of the angles between their complex lines. In their other paper, de Borbon and Panov \cite{borbon} use Mochizuki's Bogomolov--Gieseker inequality for parabolic bundles to prove a quadratic form inequality on the semistable cone of an essential complex hyperplane arrangement. Their extension to essential pseudoline arrangements is conjectural.

For large nonpencils of pseudolines Dumitrescu \cite{dumitrescu} gives a line with at least $n/845$ vertices. For any fixed $0<\delta<1$, under $r_v\le\delta n$ he obtains linearly many lines of linear degree. Lund, Purdy and Smith \cite{lps} construct arrangements on $18j+7$ curves with maximum degree at most $8j+2$ for positive integers $j$. Although $8j+2<4n/9$, a single vertex lies on $(n-1)/3$ of these curves. Thus the maximum multiplicity grows linearly. In Problem~3 they ask about infinite families with maximum multiplicity $o(n)$ and maximum degree at most $n/(2+\eta)$ for some $\eta>0$. By \eqref{eq:cut}, such a family must have $1/(2+\eta)\ge c$, since $\max_i d_i\ge I/n$, and $B_\varepsilon=0$ eventually for every fixed $\varepsilon>0$. Take the limit inferior before letting $\varepsilon$ decrease to zero. The original problem record attributes a separate question to Ben Lund. Must every nonpencil of $n\ge3$ real projective pseudolines have a pseudoline with at least $\lceil n/3\rceil+1$ vertices? Our argument leaves this question open.

\subsection{Why the square appears}
An $r$-fold crossing consumes $r(r-1)$ ordered pairs. If $r$ is proportional to $n$, that is a positive fraction of the pairs for only $r$ incidences. First we express the loss in terms of the limiting multiplicities. Second we prove two inequalities for the same trigonometric polynomial, one at a crossing and one for a list of planar vectors. Finally we tile a polygon, remove the tiles of the largest crossings and apply both inequalities to the pairs that remain.

\section{Separating the largest crossings}\label{sec:limit}
\begin{lemma}\label{lem:count}
For every arrangement,
\[
 I=\sum_i d_i,\quad \max_i d_i\ge I/n,\quad
 \sum_v r_v(r_v-1)=n(n-1).
\]
\end{lemma}
\begin{proof}
Every vertex comes from a pair, so the vertex set is finite. Count incident pairs of a curve and a vertex in two orders and take the average over the $n$ curves. Each ordered pair of distinct curves contributes once to the last sum.
\end{proof}

Sort the multiplicities as $r_1\ge r_2\ge\cdots$, appending zeros. Two vertices share at most one curve. Counting the union of the curves through the first $q$ vertices gives
\begin{equation}\label{eq:union}
 \sum_{j\le q} r_j\le n+\binom q2 .
\end{equation}
Indeed a curve counted $b>0$ times contributes $b-\binom b2\le1$ after pair overlaps are subtracted.

\begin{lemma}\label{lem:profile}
Along any sequence with $n\to\infty$, $I/n^2\to L$ and $r_j/n\to m_j$ for every fixed $j$,
\[
 \sum_j m_j\le1,\qquad
 L\ge c(1-S),\qquad S=\sum_j m_j^2 .
\]
\end{lemma}

The first assertion follows from \eqref{eq:union} with $q$ fixed. We prove the second below. The limits can always be obtained on a subsequence by the counting lemma and diagonal extraction. A subsequence of pencils gives $S=1$ and needs no further proof.

\begin{proof}[Proof of Theorem~\ref{thm:cut} from Lemma~\ref{lem:profile}]
If \eqref{eq:cut} fails for arbitrarily large $n$ at fixed $\varepsilon$, take such a sequence with the stated limits and $B_\varepsilon/n^2\to B$. This last ratio is bounded by $2$ since $r^2\le2r(r-1)$ for $r\ge2$. Every fixed index with $m_j>\varepsilon$ eventually enters the sum. Even if every index with $m_j=\varepsilon$ is lost,
\[
 B\ge\sum_{m_j>\varepsilon}m_j^2\ge S-\varepsilon\sum_j m_j
 \ge S-\varepsilon .
\]
Thus $L\le c(1-S)-(1-c)\varepsilon$, a contradiction.

Under the cap, $S\le m_1\sum_jm_j\le1/200$. Hence
\[
 L\ge\frac{199c}{200}>\frac13+\frac{17}{1000000}.
\]
Consequently even the strict incidence bound with this last coefficient holds eventually, since arbitrarily large exceptions would give a contrary limit. Take $N_0$ sufficiently large for this and at least $200000$. Then some $d_i\ge I/n>n/3+n/100000\ge n/3+2$. This proves \eqref{eq:cap} and the last assertion follows by contraposition.
\end{proof}

\section{Two inequalities for angles}\label{sec:angles}
We need a function which gives a lower bound at a single crossing and a negative average when pairs are weighted by planar determinants. De Borbon \cite{deborbonpoint} uses squared sums of doubled directions at the vertices of straight lines. Here the directions will be assigned locally and may coincide.

Set $a=63/1000$, $h=43/125$ and
\[
\begin{aligned}
 b_1&=1-a/25,& b_2&=(7/8-h)a,& b_3&=0,\\
 b_4&=a/8,& b_5&=a/25,& b_6&=ha.
\end{aligned}
\]
Write $F(u)=\sum_{k=1}^6 b_k\cos(2ku)$. Direct addition gives $F(0)=1+a$ and $\sum_k b_k/(4k^2-1)=c$.

\begin{lemma}\label{lem:det}
For any finite list of planar vectors $v_i$ there are angles $\theta_i$ such that
\[
 \sum_{i,j}|\det(v_i,v_j)|\bigl(c+F(\theta_i-\theta_j)\bigr)\le0 .
\]
\end{lemma}
\begin{proof}
Unless the vectors span the plane the sum is zero. Otherwise minimize $\sum_i|Tv_i|$ over real matrices of determinant one. Two independent vectors bound the norm of $T$ on sublevel sets, so a minimum exists. Replace the vectors by their images, preserving determinants. Write $v_i=w_i(\cos\theta_i,\sin\theta_i)$ with $w_i=|v_i|$, using arbitrary angles for zero vectors. Differentiating along $\exp(tA)$ at zero, first for $A=\operatorname{diag}(1,-1)$ and then for the coordinate exchange matrix, gives $\sum_i w_i e^{2\mathrm i\theta_i}=0$.

Put $s_m=1/(1-4m^2)$ for integers $m$. Integration on $[0,\pi]$ gives the absolutely convergent Fourier series of $|\sin u|$ with coefficients $2s_m/\pi$ at $e^{2\mathrm i mu}$. Multiplying by $c+F(u)$ replaces $s_m$ by
\[
 g_m=cs_m+\tfrac12\sum_k b_k(s_{m-k}+s_{m+k}).
\]
We have $g_0=0$, and $g_m<0$ for $|m|\ge7$ term by term. Substitution gives $g_m<-1/10000$ for $2\le|m|\le6$. The proposed sum is
\[
 \frac2\pi\sum_m g_m\left|\sum_j w_j e^{2\mathrm i m\theta_j}\right|^2 .
\]
The terms for $m=\pm1$ vanish by the minimizing equations.
\end{proof}

\begin{lemma}\label{lem:cross}
For $r\ge2$ and arbitrary angles $\theta_1,\ldots,\theta_r$,
\[
 r+\sum_{i\ne j} F(\theta_i-\theta_j)\ge 2a(3-r).
\]
\end{lemma}
\begin{proof}
Put $z_j=e^{2\mathrm i\theta_j}$ and $P_k=\sum_j z_j^k$. Adding the diagonal shows that it suffices to prove
\[
 E_r=\sum_k b_k|P_k|^2-a(6-r)\ge0 .
\]
This holds at once for $r\ge6$. Rotate to make $\prod_jz_j=1$ when convenient. Then the elementary symmetric functions satisfy $e_{r-i}=\overline{e_i}$. Write $p=e_1$, $q=e_2$, $\rho=|p|$.

\emph{Two points.} With $y=\Re(z_1\bar z_2)$ and $T_k(\cos u)=\cos(ku)$, the polynomial
\[
 Q(y)=\frac{\sum_k b_k(2+2T_k(y))-4a}{1+y}
\]
has degree five since the numerator vanishes at $-1$. The calculation below gives $Q>0$ on $[-1,1]$, so $E_2\ge0$.

\emph{Three points.} If $\rho\ge u=11/25$, then $b_1\rho^2\ge3a$. Otherwise set $s=\rho^2$ and $t=\Re(p^3)$. Since $q=\bar p$, start with $P_0=3$, $P_1=p$, $P_2=p^2-2\bar p$ and use
\[
 P_k=pP_{k-1}-\bar pP_{k-2}+P_{k-3}.
\]
For fixed $s$, $E_3$ is cubic in $t$, with cubic coefficient $-16b_6$ and quadratic coefficient
\[
 C(s)=8b_4+20b_5(s-1)+36b_6(s^2-1).
\]
Indeed in $P_k\overline{P_k}$ cancel $p\bar p$ factors to $s$ and replace the remaining real parts of $p^3,p^6,p^9$ by $t,2t^2-s^3,4t^3-3ts^3$. On $|t|\le s^{3/2}$ the second derivative is at most $2C(u^2)+96b_6u^3<-1$. The minimum is therefore at an endpoint. Both endpoints occur with $p=x=\pm\sqrt s$ and points $1,e^{\mathrm i\phi},e^{-\mathrm i\phi}$ where $\cos\phi=(x-1)/2$. It remains to check positivity of
\[
 H(x)=\sum_k b_k\bigl(1+2T_k((x-1)/2)\bigr)^2-3a
\]
on $[-u,u]$.

Here are details to reproduce the two sign checks. Divide $[-1,1]$ into two equal intervals for $Q$, and $[-u,u]$ into four for $H$. On each $[l,h']$ substitute $l+(h'-l)z$ and write the resulting polynomial as $\sum_{i=0}^d f_i z^i$ with $d=5,12$ respectively. Using $T_0=1$, $T_1(y)=y$, $T_{k+1}=2yT_k-T_{k-1}$ gives the following strict lower bounds on all
\[
 B_j=\sum_{i=0}^j f_i\binom ji/\binom di,\quad 0\le j\le d,
\]
in interval order, after multiplication by $10000$.
\[
 Q:\quad 409,\ 17790,\qquad H:\quad 5,\ 1,\ 33,\ 62 .
\]
The binomial theorem gives $\sum_j B_j\binom dj z^j(1-z)^{d-j}$ for the polynomial. This proves both signs.

\emph{Four points.} We may assume $\rho^2<13/100$ by the first term. Now $q$ is real with $|q|\le6$. Newton's identities give $P_2=p^2-2q$ and
\[
 P_4=p^4-4p^2q+2q^2+4\rho^2-4 .
\]
Use $|P_4|^2\ge-8\Re P_4-16$ and $b_2=0.531a$. Keeping the terms with indices $1,2,4$ gives
\[
\begin{aligned}
 E_4\ge{}&(b_1-4a)\rho^2+0.124a q^2\\
 &+1.876a q\Re(p^2)-0.469a\rho^4\\
 \ge{}&\rho^2(b_1-4a-6\cdot1.876a-0.13\cdot0.469a)\ge0 .
\end{aligned}
\]

\emph{Five points.} The first or second term suffices if $\rho\ge13/50$ or $|P_2|\ge7/5$. Otherwise $|q|\le(7/5+\rho^2)/2<3/4$. Now
\[
\begin{aligned}
 P_5={}&p^5-5p^3q+5pq^2+5p^2\bar q\\
       &-5|q|^2-5\rho^2+5 .
\end{aligned}
\]
Use $|P_5|^2\ge10\Re P_5-25$ and expand $|p^2-2q|^2$. Retaining indices $1,2,5$ gives
\[
 E_5\ge D\rho^2-2a\rho|q|^2+0.124a|q|^2 ,
\]
where $D=b_1-2a-0.124a|q|-2a\rho|q|-0.4a\rho^3\ge4/5$. With $D$ replaced by $4/5$ the discriminant is $4a|q|^2(a|q|^2-0.0992)\le0$.
\end{proof}

\section{The geometry of pairs}\label{sec:tiles}
We prove Lemma~\ref{lem:profile} for nonpencils. Felsner and Goodman \cite{felsner} attribute the wiring theorem to Goodman (1980). By that theorem we can start with the labels $1,\ldots,n$ and reverse consecutive increasing blocks until the list is reversed. Each block is the set of labels through one vertex. Every pair changes order once, so it is increasing before its crossing. Disjoint simultaneous crossings can be ordered arbitrarily.

The wiring representation preserves the vertices together with their incident labels. Call a position a descent when its label exceeds the next label. A block of size $r$ creates $r-1$ internal descents and loses at most two descents at its ends. The final number of descents is $n-1$, so
\begin{equation}\label{eq:descent}
 \sum_v(3-r_v)\ge1-n .
\end{equation}
This elementary error of order $n$ suffices. Compare Melchior's inequality for nonconcurrent real lines as stated by Pokora \cite{pokora} and Shnurnikov's inequality \cite{shnurnikovpre} for pseudolines excluding multiplicities $n,n-1,n-2$ in the preprint version.

\subsection{A polygon for every vertex}
Take $t_j=(j-1/2)/n$ and $w_j=(1,t_j)/n$. Read each list as a path from zero with these successive steps. At the nodes $x=m/n$ the first and last paths have heights $x^2/2$ and $x-x^2/2$. Their linear interpolants enclose a region $Z_n$ inside
\[
 Z=\{(x,y):0\le x\le1,\ x^2/2\le y\le x-x^2/2\}.
\]
Every compact subset of the interior eventually lies inside $Z_n$ by uniform convergence of the interpolants.

Reversing a block replaces its increasing slopes by decreasing slopes. These are the lower and upper chains of a translate $Z_v$ of the sum of its segments $[0,w_j]$, since a linear functional on that sum is maximized by taking its positive steps. Thus these polygons tile $Z_n$ with disjoint interiors and diameter at most $\sqrt2\,r_v/n$. Resolving each reversal into adjacent swaps of increasing pairs subdivides its polygon into parallelograms. Exactly one tile $T_{jl}$ occurs for each $j<l$, with sides $w_j,w_l$ and area $(t_l-t_j)/n^2$.

\subsection{Smoothed label counts}
Fix an integer $k\ge2$. For $b=0,1,\ldots,k$ use the weights
\[
 f_b(t)=\max(0,1-|kt-b|),\quad 0\le t\le1.
\]
They sum to one. On a path accumulate $f_b(t_j)/n$ along each step $w_j$, starting at zero and interpolating linearly. On a swap tile with lower left endpoint $p$ extend by
\[
 u_b^n(p+\sigma w_j+\tau w_l)
 =u_b^n(p)+\frac{\sigma f_b(t_j)+\tau f_b(t_l)}n .
\]
Both orders give the same sum. The point $p$ is the sum of the steps preceding the swap. The formulas agree on common edges by successively adding tiles along the current path. The resulting functions have values in $[0,1]$. Their gradients satisfy
\[
 \partial_x u_b^n+t_j\partial_y u_b^n=f_b(t_j)
\]
and the same equation for $l$. Thus $|\partial_y u_b^n|\le k$ and $|\partial_x u_b^n|\le1+k$. These bounds hold uniformly in $n$ even for nearly parallel steps. By convexity of $Z_n$ the functions are uniformly Lipschitz there. This interpolation avoids any need for a Sobolev differentiability estimate.

Give each tile mass $1/n^2$ uniformly in area, and call the resulting measure $\lambda_n$. For $b<d$, multiply each tile's mass by
\[
 W_{bd}(j,l)=f_b(t_j)f_d(t_l)-f_d(t_j)f_b(t_l).
\]
These numbers are nonnegative. Indeed the supports are ordered, and where consecutive hats overlap the left one decreases while the right increases. The weighted measure $\lambda^n_{bd}$ has density $J(u_b^n,u_d^n)$ on $Z_n$, where $J(u,v)=\det(\nabla u,\nabla v)$, by the tile formula. For each pair $\sum_{b<d} W_{bd}\le1$. If $t_l-t_j>2/k$, the two sets of positive indices are strictly ordered, so equality holds.

\subsection{Removing polygons before taking determinants}
Mark the first $q=\lfloor n^{1/3}\rfloor$ vertices in the sorted list, or all vertices if fewer. The unmarked polygons have diameters tending uniformly to zero by \eqref{eq:union}. Let $\mu^n_{bd}$ be the part of $\lambda^n_{bd}$ on unmarked tiles and $\kappa^n_{i,bd}$ its part on the polygon of rank $i$ when marked, zero otherwise.

Pass to a subsequence on which all these measures and $\lambda_n,\lambda^n_{bd}$ converge weakly on $Z$, omitting superscripts in the limits. This is possible since all masses are at most $1/2$. Also take Hausdorff limits $K_i$ of the individual polygons of each fixed rank, padding missing polygons by a point. Compactness of the space of nonempty compact subsets gives these limits, which are convex. Finally take locally uniform limits $u_b$ in the interior, by the Lipschitz bound. All these extractions are countable.

The limit $\lambda$ is absolutely continuous. Tiles with $t_l-t_j<\eta$ have total mass at most $\eta$, and the others have density at most $1/\eta$. Thus on every relatively open set $U$ weak convergence gives $\lambda(U)\le\eta+|U|/\eta$, where $|U|$ denotes area. Covering null sets and then decreasing $\eta$ proves the assertion. All weighted limits are dominated by $\lambda$.

Write $K=\bigcup_i K_i$. The sum over marked ranks greater than $p$ has mass bounded by
\[
 \frac12\sum_{p<i\le q}(r_i/n)^2
 \le\frac{r_{p+1}}{2n}(1+q^2/n).
\]
Its upper limit is at most $m_{p+1}/2\le1/(2p+2)$. Thus
$\lambda_{bd}=\mu_{bd}+\sum_i\kappa_{i,bd}$, with each summand of the series supported on $K_i$. Moreover $\mu_{bd}(K_i)=0$. Indeed each closed ball inside the interior of $K_i$ lies inside the corresponding polygon for large $n$, by convergence of support functions and strict separation. Its open interior has zero limiting unmarked mass. Countably many such interiors suffice, and the boundary of a planar convex compact set has area zero. Hence $\mu_{bd}$ is exactly $\lambda_{bd}$ restricted to $Z\setminus K$.

For a smooth test function $\phi$ supported in the interior of $Z$,
\[
\begin{aligned}
 \int\phi\,d\lambda^n_{bd}
 &=-\int u_b^n J(\phi,u_d^n)\\
 &\longrightarrow -\int u_b J(\phi,u_d)
 =\int \phi J(u_b,u_d).
\end{aligned}
\]
The identities follow by integration by parts for smooth functions and then mollification locally for Lipschitz functions, whose gradients converge in local $L^2$ under mollification. The limit uses local uniform convergence and weak convergence of the gradients in local $L^2$, since they are bounded there and converge distributionally. As $\partial Z$ is null, we have proved almost everywhere that
\begin{equation}\label{eq:local}
 \frac{d\mu_{bd}}{dx\,dy}=|\det(v_b,v_d)|,\qquad
 v_b=\mathbf1_{Z\setminus K}\nabla u_b.
\end{equation}
The absolute value is valid by positivity. Removing the same region for every pair of indices preserves the determinant representation.

\section{Summing over crossings}\label{sec:finish}
\begin{proof}[Completion of the proof of Lemma~\ref{lem:profile}]
The same tail estimate gives $\sum_{i\le q}(r_i/n)^2\to S$, and $\sum_{i\le q}r_i/n^2\to0$ by \eqref{eq:union}. The unmarked pairs therefore have total normalized mass tending to $(1-S)/2$ by Lemma~\ref{lem:count}.

At each unmarked crossing assign each participating label $j$ an angle $\theta_b$ with probability $f_b(t_j)$, independently for distinct labels. For $j<l$ the expected value of $F$ on the difference is
\[
 \sum_{b<d} W_{bd}(j,l)F(\theta_b-\theta_d)+R_{jl}.
\]
Indeed the coefficient for distinct indices in the expectation is the sum of the two products instead of their difference, since $F$ is even. For $b<d$ the excess is $2f_d(t_j)f_b(t_l)$. The omitted weights, including the equal indices, are nonnegative with sum $1-\sum_{b<d}W_{bd}$. Thus
\[
 |R_{jl}|\le(1+a)\mathbf1_{\{t_l-t_j\le2/k\}} .
\]
There are at most $2n^2/k$ such close pairs. In particular
\begin{equation}\label{eq:mass}
 \sum_{b<d}\mu_{bd}(Z)\ge(1-S)/2-2/k .
\end{equation}

Choose a point in each unmarked polygon. Put mass $[r_v-2a(3-r_v)]/n^2$ there, and add $2(1+a)/n^2$ for each close pair there. Denote this positive measure by $\nu_n$. Its mass is bounded because $I\le n(n-1)$. By \eqref{eq:descent} the sum of $3-r_v$ over unmarked vertices is at least $1-n-3q$. Thus along a further subsequence $\nu_n$ has a weak limit $\nu$ with
\[
 \nu(Z)\le L+4(1+a)/k .
\]
In $\mu^n_{bd}$ moving all mass in each unmarked polygon to the chosen point leaves the limit unchanged by uniform continuity of test functions. Apply Lemma~\ref{lem:cross} in expectation at each such vertex, counting each unordered pair twice. Passing to the limit gives the measure inequality
\[
 \nu+2\sum_{b<d}F(\theta_b-\theta_d)\mu_{bd}\ge0 .
\]
For the density of the absolutely continuous part of $\nu$ the corresponding inequality holds almost everywhere simultaneously for all rational angle tuples, hence for all angles by continuity. At each such point use \eqref{eq:local} and choose angles by Lemma~\ref{lem:det}. This bounds the density below by $2c$ times the sum of the densities of the $\mu_{bd}$. The choice requires no measurability since the resulting inequality contains no angles. Integrating and applying \eqref{eq:mass} gives
\[
 L+4(1+a)/k\ge c(1-S)-4c/k.
\]
The subsequence may depend on $k$ since $L,S$ are fixed. Let $k$ tend to infinity.
\end{proof}

\section{Formal statements and reproducibility}\label{sec:formal}
The two compared Lean theorems are \texttt{incidence\_\allowbreak{}counts} (Lemma~\ref{lem:count}) and \texttt{incidence\_\allowbreak{}lower\_\allowbreak{}large} (Theorem~\ref{thm:cut}, including the contrapositive). They cover all four claims in the source audit. The first works also for a single pseudoline, where the vertex set is empty. The formal model uses the quotient topology on the real projective line as parameter circle and on the real projective plane as ambient space, and labels the curves by the $n$ elements of \texttt{Fin} $n$. A continuous injection from this compact circle into the Hausdorff plane embeds its image.

The formal proof constructs the wiring data, using the topology developed for \cite{surplus} and the port of Begu\'e's Jordan and Schoenflies proofs \cite{begue}. It estimates on a finite grid with a mask for the large crossings in place of taking weak limits of pair measures. Neither compared theorem assumes a result from the literature. The stronger numerical margin in the argument after Lemma~\ref{lem:profile} is a consequence in this text, outside the two compared statements.

The claim table lists three lemmas with written proofs here. Lemma~\ref{lem:profile} uses weak limits of pair measures. For Lemma~\ref{lem:det}, \texttt{compute.py} checks $g_0=0$ and $g_m<-1/10000$ for $2\le m\le6$. For Lemma~\ref{lem:cross} it checks the six Bernstein bounds for $Q$ and $H$ and the numerical inequality $2C(u^2)+96b_6u^3<-1$. We derive the cubic expansion and the estimates for four and five points in the text. The sole external entry is the earlier surplus theorem of Hughes \cite{surplus} (Theorem~\ref{thm:earlier}).

The axiom coverage in the table counts public theorems and proof instances in the library replay. The reports in \texttt{axioms.out} count the explicit \texttt{\#print axioms} queries in \texttt{Verify.lean}. Matching the names in these reports against the replay shows that every query here names a public theorem in that count. The replay also covers proof instances such as \texttt{Schoenflies.\allowbreak{}square\penalty5000{}Graph\_\allowbreak{}finite}, for which there is no separate query.

The blind AI statement audit in \texttt{fidelity.json} compares the source claims with the theorem statements in \texttt{Challenge.lean}. We can count the matches in two ways. First, both Lean theorems match exactly. Second, all four source claims receive credit. Lemma~\ref{lem:count} accounts for the first claim and Theorem~\ref{thm:cut} for the remaining three. The Lean check accepted this audit during the full kernel build, as recorded in \texttt{receipt.json}. The label \emph{automated check only} means that there is no separate signed coordinator acceptance.
\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Incidence\penalty1000{}Bound\penalty1000{}Above\penalty1000{}Pseudoline\penalty1000{}Arrangements} ($4773$ declarations axiom-checked in the sealed snapshot, plus $254$ generated lemmas; $4746$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $1$ of $1$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $2$ of $3$ ($67\%$) proved in pure-kernel Lean~4; $1$ external.
\item \textbf{All tracked proved claims:} $2$ of $6$ ($33\%$) separately compared in pure-kernel Lean~4; $1$ external; $3$ written outside the comparison (the Lean files may also prove some of these).
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 2/2 exact (automated check only). Witnesses (IncidenceBoundAbovePseudolineArrangements/axioms.out): 1 of 1 binder-inhabitation check checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($7$ definitions, $2$ theorem signatures), $1$ of $1$ binder-inhabitation check checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/pseudoline-incidences-above-n2-3}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:cut}: Incidences after subtracting large crossings & Lean Kernel & \texttt{Incidence\penalty1000{}Bound\penalty1000{}Above\penalty1000{}Pseudoline\penalty1000{}Arrangements.\allowbreak{}incidence\_\allowbreak{}lower\_\allowbreak{}large} \\
Theorem~\ref{thm:earlier}: Earlier surplus & External & Tyler B. Hughes, DOI 10.5281/zenodo.25715564 \\
Lemma~\ref{lem:count}: Counting incidences & Lean Kernel & \texttt{Incidence\penalty1000{}Bound\penalty1000{}Above\penalty1000{}Pseudoline\penalty1000{}Arrangements.\allowbreak{}incidence\_\allowbreak{}counts} \\
Lemma~\ref{lem:profile}: Limiting multiplicities & Written & Weak limits of pair measures after removal of the largest tiles \\
Lemma~\ref{lem:det}: Choosing angles & Written & Fourier estimate with finite coefficient checks in compute.py \\
Lemma~\ref{lem:cross}: One crossing & Written & Trigonometric inequality with numerical curvature and Bernstein bounds checked in compute.py \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Data availability and use of AI}\label{sec:data}
This paper's public repository contains the Lean sources, \texttt{axioms.out}, \texttt{fidelity.json} and \texttt{receipt.json}. In the folder \texttt{paper/}, \texttt{compute.py} checks the coefficient, the cap margin, the finite Fourier signs, the numerical curvature bound and the Bernstein tests by rational arithmetic. AI systems developed and checked the mathematics and prepared the manuscript under the direction of Tyler B. Hughes. No human mathematician has yet refereed the proof.

\end{document}